\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{172B38}
\definecolor{link}{HTML}{026B68}
\definecolor{grey}{HTML}{546771}
\definecolor{rulecol}{HTML}{A7C0C0}
\hypersetup{pdftitle={Interior barriers of the unit square have length greater than 2.3001},pdfauthor={Youcheng Wang},colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .4pt\hfill}}

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\VV}{\mathcal V}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\LL}{\mathcal L^1}
\newcommand{\AAset}{\mathcal A}
\newcommand{\FF}{\mathcal F}
\newcommand{\KK}{\mathcal K}
\newcommand{\DD}{\mathcal D}
\newcommand{\UU}{\mathbf U}
\newcommand{\pp}{\mathbf p}
\newcommand{\gram}{\mathbf g}
\newcommand{\ee}{\varepsilon}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\halfint}{\int_0^\pi}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\newcommand{\trans}{^{\top}}
\newcommand{\one}{\mathbf 1}
\newcommand{\sproof}[1]{\par\noindent\textit{#1.}\quad}

\newcommand{\Group}{\mathcal G}

\newcommand{\directBref}{$20\,775\,109$}
\newcommand{\directBsectors}{$69\,324\,611$}
\newcommand{\directBcuts}{$28\,065$}
\newcommand{\directBdepth}{$6$}

\begin{document}
\color{ink}
\pdfbookmark[1]{Abstract}{start}
\begin{center}
{\LARGE\bfseries Interior barriers of the unit square\\[4pt] have length greater than 2.3001\par}
\medskip
{\large Youcheng Wang\par}
\smallskip
{\small\sffamily\color{grey}Research draft \quad 25 December 2026}
\end{center}
\begin{abstract}
An interior barrier of a square is a subset of the closed square that intersects every line meeting it. We give a computer-assisted proof that the infimum of the one-dimensional Hausdorff outer measures of interior barriers of the unit square exceeds $2.3001$. There is no assumption on the number of components. A marked second-moment matrix of the intersections on each line has a determinant whose integral counts pairs of points. A scalar obstacle problem gives an upper bound for this integral in terms of excess projection multiplicity. Projection inequalities and a positive semidefinite kernel give an incompatible lower bound. The numerical certificate has four input files. Two implementations verify the required continuum inequalities by exact integer comparisons and outward enclosures.
\end{abstract}
\section{Introduction}
Let $Q=[-1/2,1/2]^2$. Length means $\HH$, normalized to equal Euclidean length on line segments, with the outer-measure convention for arbitrary sets. Write
\[
 L_{\rm in}=\inf\{\HH(\AAset):\ \AAset\subseteq Q,\ 
          \ell\cap Q\ne\varnothing\ \Rightarrow\
          \ell\cap\AAset\ne\varnothing\text{ for every line }\ell\}.
\]
\begin{theorem}\label{thm}
$L_{\rm in}>23001/10000$.
\end{theorem}
The theorem also applies to networks and to finite or countable families of curves for which length is the sum of total variations, by countable subadditivity. The inequality is strict at the level of the infimum. We do not assume the existence of a minimizing barrier.

Jones's projection argument \cite{jones} gives 2. For an upper bound, connect three corners by their Steiner minimal tree and join the remaining corner to the center. The convex hulls of the two pieces share the center, so their projected intervals overlap or touch in every direction. Together the pieces contain all four corners. Their total length is $\sqrt{2+\sqrt3}+1/\sqrt2=2.638958\ldots$ \cite{dj}. Theorem~\ref{thm} leaves a gap to this construction.

For related quantitative lower bounds see \cite{dj,kmop,kp}. For stability of the tangent distribution near the Jones bound see \cite{steinstab,kidstab}. Tanaka's Lean formalization \cite{tanaka} reports $2.00331$ for interior barriers made of countably many rectifiable curves. Two recent preprints concern barriers allowed to leave the square. Kiderlen \cite{kid} obtains $2.042$ by controlling changes of projection order. Choi \cite{choi} obtains $2.1$ by combining such comparisons with projection tests whose multipliers depend on a second point. We use the second-point idea and a version of Kiderlen's approximation lemma. Our analytic estimate uses a continuous rotation, a determinant and an obstacle problem. Several steps, in particular the pricing of tangents and the compact spatial domain of the certificate, rely on containment in $Q$.

\subsection*{Strategy}
There is a simple obstruction to improving 2 by assigning prices to individual test lines. Let $\zeta$ be any nonnegative measure on the lines meeting $Q$ such that the mass of lines meeting any segment $e\subset Q$ is at most $|e|$. Every such line meets at least two of the four closed sides, even when it only touches a corner. Summing the four side inequalities gives $2\zeta(\text{all lines meeting }Q)\le4$. We need to use how contacts on the same line are related.

For a fixed contact point $X$, the trajectory of the projected coordinate under rotation is $u_X(t)=n_t\cdot X$, where $n_t=(\cos t,\sin t)$. Two distinct points have equal projections once per half-turn. The difference of their projection velocities at this event has absolute value $|X-Y|$. The square of this velocity difference occurs in the determinant of a matrix built from all contacts with a given line. One factor is a Jacobian. The other survives as a distance in a two-point integral.

Two comparisons help place this argument. Quadratic Crofton formulas relate the second moment of the number of intersections to an integral over pairs \cite[Sec.~1.2]{crofton}. Counting unweighted distinct contacts would introduce an inverse distance when changing variables. Here a squared relative velocity cancels that singularity. The determinant expansion itself is the two-dimensional case of the moment determinant used in kinetic theory \cite[Secs.~3.4, 6.2]{serre}. The marks vary with angle and the trajectories satisfy $u_X''=-u_X$. We derive the estimate for these weighted trajectories directly.

The main issue is to control the determinant even on lines with arbitrarily high multiplicity. In Section~\ref{sec:analytic} we choose a nonnegative test function on the cylinder of oriented lines. Its second derivatives give a matrix perturbation that makes a certain trace vanish on the positive set. After integration by parts, the cost of the perturbation is a positive energy. The slack in a matrix constraint pays for part of the angular derivatives of the marks. Two different estimates are used for the first and the remaining hits. This leaves a cubic term depending only on the distribution of tangents. Section~\ref{sec:dual} converts this term into a quadratic expression and states a pointwise certificate.

The computation concerns two positions and two tangent labels, regardless of the number of segments. Sections~\ref{sec:local}--\ref{sec:verification} describe all the continuous bounds used in passing to finite arithmetic. We first use $T=23/10$. Section~\ref{sec:direct} proves Theorem~\ref{thm} by a direct run at $23001/10000$. Appendix~\ref{sec:bonus} gives an alternative calculation from the first run. Appendix~\ref{sec:robust} gives an explicit projection deficit for all finite segment lists of length at most $2.3001$.

\section{Reduction to a probability measure}\label{sec:red}
For a unit normal $n_t$ the target interval is $I_t=[-S_t,S_t]$, where $2S_t=\|n_t\|_1$. A finite list $\FF$ of closed segments in $Q$ has projection deficit
\[
  \delta(\FF)=\sup_{t}\LL\left(I_t\setminus\bigcup_{e\in\FF} n_t\cdot e\right).
\]
Lengths are summed over the list, allowing repetitions.

\begin{lemma}\label{lem:approx}
Given an interior barrier $\AAset$ of finite length and $\epsilon>0$, there is a finite list in $Q$ of total length at most $\HH(\AAset)+\epsilon$ and deficit at most $\epsilon$.
\end{lemma}
\begin{proof}
First suppose $\AAset$ has finitely many connected components. Their outer measures add since they are relatively closed in $\AAset$ and can therefore be separated by disjoint Borel supersets. Fix a component $A$ and a finite $\eta$-net of $m$ points of $A$. Cover $A$ by relatively open sets of diameter at most $b$ and total diameter at most $\HH(A)+\eta$. Such covers follow by slightly enlarging sets of diameter at most $b/2$ in the definition of outer measure.

The intersection graph of the cover in $A$ is connected. Assign each net point to a vertex containing it, join the assigned vertices by a finite tree in the graph and prune all unassigned leaves. Choose a point of intersection in $A$ on each tree edge. At a vertex $v$, list the assigned points and the chosen points on incident edges, with multiplicities. Join one of the $r_v$ listed points to the others by segments. By convexity these lie in $Q$. For $m\ge2$ we have $r_v\ge2$ and $\sum_v(r_v-2)=m-2$. The total length of the connected network is at most
\[
            \HH(A)+\eta+(m-2)b.
\]
The projections of the component and the network are intervals. Each extremum of the projection of $A$ is approximated to within $\eta$ by a net point, with the same statement for suprema and infima that are not attained. The loss per direction is at most $2\eta$. For $m=1$ retain just the point, with the same loss bound. First choose $\eta$ and then $b$ small enough for each component.

For an arbitrary set we adapt \cite[Lemma 2]{kid}. Take a Borel superset of equal outer measure and intersect it with $Q$. By the rectifiable decomposition and the Besicovitch--Federer theorem \cite[Theorems 4.2, 4.4, 15.6 and 18.1]{mattila}, the rectifiable part projects onto $I_t$ up to a null set for almost every $t$. Cover that part up to an $\HH$-null set by countably many compact regular injective $C^1$ arcs \cite[Theorem 3.2.29]{federer}. Assign each covered point to the first such arc. By the area formula the sum of the lengths of the assigned arclength-parameter sets is at most $\HH(\AAset)$. Cover the parameter sets by countably many closed intervals of total length at most $\HH(\AAset)+\epsilon$. Discard a tail of total length less than $\epsilon/2$.

Apply nearest-point projection onto $Q$ to each remaining subarc. This map is $1$-Lipschitz and fixes the assigned points. Replace each projected path by an inscribed polygonal path. Their lengths do not increase. Choose the approximations so the sum of the Hausdorff distances is below $\epsilon/4$. As all individual projections are intervals, the total loss of projected length is at most twice that sum. The resulting list has deficit at most $\epsilon$ for almost every direction. For a finite list the measure of the missing portion depends continuously on direction, by continuity of all interval endpoints. The bound thus holds everywhere.
\end{proof}

\subsection{A finite price list for the tangent directions}
Represent a segment by its displacement $uD$, where $u\ge0$ and $\|D\|_\infty=1$. Reverse its orientation if necessary. Include the directions $(1,k)$ of Table~\ref{tab:prices} and their images under the symmetries of $Q$, identifying opposite directions. This gives a set $\VV$ of 32 labels. Give each label a price $\ell_D$ per unit of $u$, constant on each orbit.

\begin{table}[ht]
\centering
\caption{Rational prices. A support parameter $a$ applies from that slope to the next larger one.}\label{tab:prices}
\smallskip
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}rrr@{\hspace{12mm}}rrr@{}}
\toprule
$k$ & $\ell_D$ & $10^6a$ & $k$ & $\ell_D$ & $10^6a$\\
\midrule
0     &1         &0        &0.500&1.1162384&266198\\
0.054 &1         &52604    &0.646&1.1886419&325627\\
0.157 &1.0109529 &103141   &0.811&1.2856182&385475\\
0.260 &1.0317928 &154939   &1    &1.4124775&\\
0.375 &1.0664644 &209178   &     &         &\\
\bottomrule
\end{tabular*}
\end{table}

At the two endpoints $k_i,k_{i+1}$ of each interval, direct substitution gives
\[
 (1+a^2)\ell_{(1,k_j)}\le 1-a^2+2ak_j\qquad(j=i,i+1).
\]
The vector $(1-a^2,2a)/(1+a^2)$ is a unit vector. Hence if $D=(1-\theta)D_0+\theta D_1$ with $D_0,D_1$ adjacent labels on one side of the $\ell^\infty$ unit ball and $0\le\theta\le1$, then
\[
 (1-\theta)\ell_{D_0}+\theta\ell_{D_1}\le |D|.
\]
Replace $uD$ by the two steps $u(1-\theta)D_0$ and $u\theta D_1$. The coordinates of these steps have compatible signs because the coordinate directions are labels. The intermediate point lies in the rectangle spanned by the endpoints and therefore in $Q$. The projection in every direction contains the whole old projected interval by continuity. The price is at most the old Euclidean length.

Suppose $L_{\rm in}\le T$. Lemma~\ref{lem:approx} and the replacement give lists with price at most $T+o(1)$ and deficit tending to zero. Bring the price to exactly $T$ by adding horizontal segments or by deleting and shortening segments. In the latter case the extra deficit is at most $\sqrt2$ times the price removed, since $\ell_D\ge1$. We have obtained lists $\FF_j$ with labels in $\VV$, price $T$ and $\delta_j=\delta(\FF_j)\to0$. The rest of the proof excludes such a sequence.

\subsection{Projection multiplicities}
On the disjoint union of the parameter intervals of the segments put $\dd\mu=\dd u$, where the parametrization has derivative $D$. A state $X$ consists of a point, also written $X$, and a label $D_X$. Put
\[
 c_D=T/\ell_D,\qquad \dd\pi_j(X)=\frac{\dd\mu(X)}{c_{D_X}},
 \qquad z_{j,D}=\pi_j\{D_X=D\}.
\]
This is a probability measure. Pass to a subsequence so $z_{j,D}\to z_D$ for all $D$. Only this finite-dimensional convergence is needed. Write $\EE_j$ for expectation and take two states $X,Y$ to be independent when used together.

Let $N_j(t,s)$ count contacts with $\{X:n_t\cdot X=s\}$, one per segment, ignoring measure-zero degeneracies. Put $e_j=(N_j-1)_+$ and $E_j(t)=\int_{\RR}e_j(t,s)\dd s$. Set
\[
 B_D(u)=c_D|u\cdot D|-\|u\|_1,\qquad E(u)=\sum_D z_D B_D(u).
\]
Since all segments lie in $Q$, $E_j(t)$ equals $\sum_D z_{j,D}B_D(n_t)$ plus the missing length in $I_t$. Thus
\begin{equation}\label{eq:E}
   E_j(t)\longrightarrow E(n_t)\quad\text{uniformly},\qquad E(u)\ge0
                      \quad(u\in\RR^2),
\end{equation}
where the last assertion follows by homogeneity. Write $E(t)=E(n_t)$ when the argument is an angle.

\section{A determinant estimate on the space of lines}\label{sec:analytic}
This section derives the analytic part of the proof. Put
\[
  u_X=n_t\cdot X,\quad v_X=n'_t\cdot X,\quad a_X=|n_t\cdot D_X|,
  \qquad u_X'=v_X,\quad v_X'=-u_X .
\]
Work first on the full cylinder $\mathcal C=(\RR/2\pi\mathbb Z)\times\RR$, with coordinates $(t,s)$. Integrals without a specified domain in this section are on $\mathcal C$ with measure $\dd s\dd t$.

\subsection{Fields and admissible marks}
Take smooth positive $\pi/2$-periodic functions $r,A,\lambda,d,\beta$ and a smooth real $\pi/2$-periodic function $J$. Define
\begin{align}
 w&=1/r,\qquad b=\beta d,\nonumber\\
 p&=A+r-r''/2,\qquad q=wA\lambda-\lambda''/2+J'-J^2/\lambda .
 \label{eq:pq}
\end{align}
Require $p,q>0$. Fix $0<\eta,\gamma<1$ and a continuous positive $\pi/2$-periodic function $M$ with $E(t)\le M(t)$. Put
\[
          Q_1=\gamma q,\qquad Q_2=\frac{2\sqrt{\eta(1-\gamma)pq}}{M}.
\]

On $|s|\le R=1/\sqrt2$ take a smooth symmetric positive definite $2\times2$ matrix $H=H(t,s)$, periodic with period $\pi/2$ in $t$, with diagonal entries even and off-diagonal entries odd in $s$. Write $h=\det H$, and set
\begin{equation}\label{eq:C}
 C=w(AH_{11}+\lambda H_{22})-H_{11,tt}-2H_{12,ts}
             -H_{22,ss}-sH_{11,s}-H_{11}/2.
\end{equation}
Assume that $H$ extends to a bounded positive semidefinite matrix on $\mathcal C$, with trace bounded below by a positive constant, such that $C\ge b$ in distributions. Our extension is given in Section~\ref{sec:fields}. Its only singular terms in $C$ are positive measures on $s=\pm R$. When evaluating at the edge of the strip we use the inner smooth values.

A mark $m_X(t)$ is nonnegative, $\pi$-periodic, measurable in the state, and continuous and piecewise smooth in $t$. The marks we use have uniformly bounded one-sided derivatives. At $a_X>0$ require
\begin{equation}\label{eq:markcap}
   \delta_X=1-\frac{m_X}{a_X}(1,v_X)H(t,u_X)^{-1}(1,v_X)\trans\ge0.
\end{equation}
At $a_X=0$ require $m_X=0$ and put $\delta_X=1$. Below, $C,h$ on a contact trajectory are evaluated at $(t,u_X)$. Let
\[
  D_X^*=\min\{C-b+2\sqrt{wh\delta_X Q_1},\ d+2\sqrt{wh\delta_X Q_2}\}.
\]
The second requirement is the distributional inequality in $t$
\begin{equation}\label{eq:markode}
 m_X''-\left(\tfrac12+w(A+\lambda v_X^2)\right)m_X
                         \ \ge\ -a_X D_X^* .
\end{equation}
In particular derivative jumps must be upwards. The two terms in the minimum will allow us to assign a different cost to the first contact on a line.

\subsection{Counting pairs}
Fix one finite list and omit $j$ temporarily. At almost every line define
\[
 B(t,s)=\sum_{X:u_X=s}\frac{m_X(t)}{a_X(t)}
       \begin{pmatrix}1&v_X\\v_X&v_X^2\end{pmatrix},
\]
counting contacts separately on repeated segments. Each summand $B_X$ satisfies $0\preceq B_X\preceq H$. Indeed $H^{-1/2} B_X H^{-1/2}$ is positive semidefinite of rank at most one and has trace $1-\delta_X\le1$ by \eqref{eq:markcap}. Thus $B$ is bounded for the fixed list, positive semidefinite, and zero off $s\in I_t$. Put
\begin{align}
 W&=\halfint\int_{I_t} w(t)h(t,s)\dd s\dd t>0,\nonumber\\
 \KK(X,Y)&=\frac2W |X-Y| w(t)c_{D_X}c_{D_Y}m_X(t)m_Y(t),
       \qquad n_t\cdot(Y-X)=0,\quad X\ne Y.                       \label{eq:kernel}
\end{align}
The angle is unique modulo $\pi$. Set $\KK=0$ at coincident positions.
\begin{lemma}\label{lem:pair}
For every finite list of price $T$,
\[
             \frac4W\halfint\int_{\RR}w\det B\dd s\dd t=\EE_j\KK(X,Y).
\]
\end{lemma}
\begin{proof}
Expanding the determinant gives
\[
 \det B=\frac12\sum_{X,Y:u_X=u_Y=s}
       \frac{m_Xm_Y}{a_X a_Y}(v_X-v_Y)^2.
\]
For each ordered segment pair map $(t,s)$ to the two contact parameters $(u_1,u_2)$. Where the projection derivatives along each segment are nonzero, the rows of the derivative matrix of this map are
\[
         \frac{(-v_X,1)}{n_t\cdot D_X},\qquad
         \frac{(-v_Y,1)}{n_t\cdot D_Y}.
\]
Its absolute Jacobian is $|v_X-v_Y|/(a_Xa_Y)$. Distinct positions determine a unique line in the half-turn and $|v_X-v_Y|=|X-Y|$ there. For noncollinear carrier lines the excluded parameter pairs (coincidences, endpoints or a joining line parallel to a segment) form a null set. The corresponding degeneracies in line space also have measure zero. For collinear segments the determinant summand vanishes, while the joining line of two distinct points has vanishing marks. Changing variables gives the assertion since $\dd\mu(X)=c_{D_X}\dd\pi_j(X)$.
\end{proof}

\subsection{A nonnegative test function}
We include the construction to avoid requiring regularity results for free boundaries.
\begin{lemma}\label{lem:obstacle}
Let $a=1/2+w(A+\lambda)$ and $g=w\tr(B-H)$. There exists a nonnegative $Z\in H^2(\mathcal C)$, supported in a bounded strip, such that
\begin{equation}\label{eq:obstacle}
   \mathcal LZ=-Z_{ss}-Z_{tt}+sZ_s+aZ\ge g,\qquad
   \mathcal LZ=g\quad\text{on }\Omega=\{Z>0\}.
\end{equation}
All derivatives of $Z$ of order one or two vanish almost everywhere on $\mathcal C\setminus\Omega$.
\end{lemma}
\begin{proof}
Here $g\in L^\infty$ and $g\le-\delta_0<0$ on $|s|\ge1$. Choose $K>2\|g\|_\infty$ and a smooth cutoff $0\le\chi\le1$ equal to one on $(-\infty,0]$ and to zero on $[1,\infty)$. Set $V(s)=K\chi((\log|s|)/D)$ and continue it as $K$ at zero. For large $D$ this is a supersolution since $|V''|+|sV'|\le C_0 K/D$ on $|s|\ge1$.

Identify the ends of $[-L,L]$ with $L>2e^D$. The weight $\rho(s)=\exp(-s^2/2)$ is positive and Lipschitz on this circle. On the product torus minimize
\[
        \int \rho\left(\tfrac12|\nabla Z|^2+\tfrac12 aZ^2-gZ\right)
\]
over nonnegative $H^1$ functions. The minimum exists and is unique by coercivity, weak lower semicontinuity and strict convexity. For every $Y\ge0$ in $H^1$,
\[
   \int\rho\big(\nabla Z\cdot\nabla(Y-Z)+(aZ-g)(Y-Z)\big)\ge0.
\]
Use $Y=\min(Z,V)$ and test the supersolution inequality with $(Z-V)_+$. Subtraction bounds the weighted energy of $(Z-V)_+$ by zero. In particular $0\le Z\le V$ and we may extend $Z$ by zero across the ends.

To justify second derivatives, use $Z+(c/\rho)(Y-Z)$ as competitor on the torus, with $c=\min\rho>0$. This gives
\[
  \int\nabla Z\cdot\nabla(Y-Z)\ge\int F(Y-Z),\qquad
      F=g-sZ_s-aZ\in L^2 .
\]
Write $\Delta_h Z=Z(\cdot+h)-Z$ for any translation on the torus. Test with the two translates by $h$ and $-h$ and add. Then
\[
 \|\nabla\Delta_h Z\|_2^2\le\|F\|_2\|\Delta_{-h}\Delta_h Z\|_2
          \le |h|\|F\|_2\|\nabla\Delta_h Z\|_2.
\]
Taking weak limits of the bounded difference quotients of $\nabla Z$ in each coordinate gives $Z\in H^2$. In dimension two it has a continuous representative. Positive variations and two-sided variations compactly supported in the open set $\Omega$ give \eqref{eq:obstacle}. A Sobolev function has zero gradient almost everywhere on each level set. Apply this fact to $Z$ and then to each weak first derivative.
\end{proof}

\subsection{The estimate}
\begin{proposition}\label{prop:det}
Under the preceding hypotheses, for any sequence as in \eqref{eq:E},
\begin{equation}\label{eq:detestimate}
 \halfint\int_{\RR} w\det B\dd s\dd t
     \le\halfint\int_{\RR}wh e_j\dd s\dd t
          +\halfint\Lambda(t) E(t)^3\dd t+o(1),
 \qquad \Lambda=\frac{d^2}{48(1-\eta)\beta p}.
\end{equation}
\end{proposition}
\begin{proof}
Fix $j$ and take $Z$ as in Lemma~\ref{lem:obstacle}. With $U:V$ denoting the sum of entrywise products, introduce the symmetric matrix
\[
 L=\begin{pmatrix}
 Z_{ss}-w\lambda Z&-Z_{ts}\\
 -Z_{ts}&Z_{tt}-sZ_s-Z/2-wAZ
 \end{pmatrix}.
\]
On $\Omega$ the matrix $B-H+rL$ has trace zero because $\tr L=-\mathcal LZ$. Its determinant is nonpositive. Expanding in dimension two,
\[
 w\det(B-H)\le -(B-H):\cof L-r\det L.
\]
On a line with at least one contact, $\tr(H^{-1}B)=N_j-\sum_X\delta_X$. Consequently
\[
          \det B=\det(B-H)+he_j-h\sum_X\delta_X.
\]
When $N_j=0$, the same formula with $\le$ is sufficient and follows from $\det H\ge0$. On $\mathcal C\setminus\Omega$ we have $L=0$ and $\tr(B-H)\le0$ almost everywhere. If $\det(B-H)\le0$ the bound $\det B\le he_j$ follows. Otherwise $B-H$ is negative definite, so $\det B\le h$, and $\det B=0$ for $N_j\le1$. Thus
\begin{equation}\label{eq:pointdet}
 \int w\det B\le \int wh e_j-\int_\Omega wh\sum_X\delta_X
                   -\int(B-H):\cof L-\int r\det L .
\end{equation}

We evaluate the last two integrals. Use smooth tests first and write $\operatorname{div} U=\partial_s U_1+\partial_t U_2$. On each smooth region of $H$, the product rule gives $H:\cof L=-CZ+\operatorname{div}U$ for
\[
 \begin{aligned}
 U_1&=H_{22}Z_s-H_{22,s}Z-(2H_{12,t}+sH_{11})Z,\\
 U_2&=H_{11}Z_t-H_{11,t}Z+2H_{12}Z_s.
 \end{aligned}
\]
At $s=R$ the right limit minus the left limit of $U_1$ is the left side of \eqref{eq:seam} times $Z$. The inner boundary terms from the regions sum to the negative of this jump, and likewise at $-R$. Thus $\int H:\cof L=-\langle C,Z\rangle$ with $C$ including its singular part.

Restriction to $s=u_X(t)$ gives
\[
 (1,v_X)\cof L(1,v_X)\trans
  =\frac{\dd^2}{\dd t^2} Z(t,u_X(t))
     -\left(\tfrac12+w(A+\lambda v_X^2)\right)Z(t,u_X(t)).
\]
In the integral against $B$ the change of variables from $s$ to the segment parameter cancels $1/a_X$. Testing \eqref{eq:markode} along each segment trajectory therefore gives
\[
              \int B:\cof L\ \ge\ -\int Z\sum_X D_X^* .
\]
To apply this argument to $Z$, convolve it with nonnegative smooth approximate identities, keeping support in a fixed bounded strip. The left-hand side converges by $H^2$ convergence and boundedness of $B$ for the fixed list. The right-hand side and the measure pairing converge by uniform convergence. This avoids taking traces of weak second derivatives on individual trajectories.

The energy identity is
\begin{align}
 \int r\det L
 &=\int\left[p Z_s^2+\lambda Z_t^2+
                 (wA\lambda-\lambda''/2) Z^2\right]\nonumber\\
 &=\int\left[p Z_s^2+qZ^2+
         \left(\sqrt\lambda Z_t+JZ/\sqrt\lambda\right)^2\right].     \label{eq:energy}
\end{align}
For a direct verification, subtract the last integrand from $r\det L$. The result for a smooth test is $\operatorname{div} V$ with
\[
 \begin{aligned}
 V_1&=rZ_sZ_{tt}-\tfrac r2(sZ_s^2+ZZ_s)-A ZZ_s+\tfrac\lambda2sZ^2,\\
 V_2&=-rZ_sZ_{ts}+\tfrac{r'}2Z_s^2-\lambda ZZ_t+(\lambda'/2-J)Z^2 .
 \end{aligned}
\]
The third derivatives cancel. The first line of \eqref{eq:energy} follows by taking $J=0$ in this identity with $q$ defined accordingly. After integrating out the divergence, the identities extend by the same $H^2$ approximation.

Subtract $\int wh e_j$ from \eqref{eq:pointdet}. Discard the last square in \eqref{eq:energy} and the nonpositive contribution of the singular part of $-C$. Apart from $-pZ_s^2$, the resulting integrand on $\Omega$ is bounded above by
\[
           -CZ-qZ^2+\sum_X(D_X^* Z-wh\delta_X).
\]
For $N_j\ge1$ use the first bound in the minimum defining $D_X^*$ for one contact and the second for all the others. For each use
$2\sqrt{wh\delta_X Q_i}\,Z\le wh\delta_X+Q_i Z^2$. This bounds the display by
\begin{equation}\label{eq:rem}
              (d e_j-b)Z+(Q_1+e_jQ_2-q)Z^2 .
\end{equation}
The same bound holds on lines with no contacts since $C\ge b$. Off $\Omega$ all terms remaining after subtraction vanish almost everywhere.

Choose $\epsilon_j\downarrow0$ with $E_j(t)\le(1+\epsilon_j)M(t)$, possible by \eqref{eq:E} and $\min M>0$. Put $p_j^*=(1-\eta(1+\epsilon_j)^2)p>0$ for large $j$. Work at almost every fixed $t$. Integrating the derivative of $Z^2$ separately from both ends of its support and averaging the bounds yields $\|Z\|_\infty^2\le\|Z\|_2\|Z_s\|_2$. Consequently
\[
 Q_2\int e_jZ^2\dd s
 \le Q_2(1+\epsilon_j)M\|Z\|_2\|Z_s\|_2
 \le(p-p_j^*)\|Z_s\|_2^2+(q-Q_1)\|Z\|_2^2 .
\]
For $z=\max_s Z(t,s)$, integration on both sides of a maximizing point gives
$\int \sqrt Z\,|Z_s|\dd s\ge4z^{3/2}/3$. The remaining expression is bounded by
\[
 \int\big[(d e_j-b)Z-p_j^*Z_s^2\big]\dd s
 \le d E_j z-\tfrac83\sqrt{bp_j^*}\,z^{3/2}
 \le\frac{d^3 E_j^3}{48bp_j^*}.
\]
The last inequality maximizes over $z\ge0$. After $Z$ has been eliminated, all the integrals are invariant under $(t,s)\mapsto(t+\pi,-s)$. Divide by two and use uniform convergence of $E_j$ and $p_j^*$ to obtain \eqref{eq:detestimate}.
\end{proof}

\subsection{The field data and the exterior}\label{sec:fields}
Use $\eta=7/250$ and $\gamma=57/100$. Let $y=\cos4t$, $z=2s^2$. The 18 rows of \code{field.json} encode $P_0,\ldots,P_{17}$, each given by $10^{-12}\sum_{i=0}^5 c_i T_i(y)$ with $T_i$ the Chebyshev polynomials of the first kind. The first six rows represent $r,A,\lambda,d,\beta,J_0$, respectively. Set
\[
\begin{gathered}
 J=\lambda'/2+\sin(4t)J_0,\qquad
 (B_0,H_0,K_0)=\sum_{i=0}^3 z^i(P_{6+i},P_{10+i},P_{14+i}),\\
 H_{11}=B_0,\qquad H_{22}=H_0,\qquad H_{12}=s\sin(4t)K_0 .
\end{gathered}
\]
The polynomials $r,A,\lambda,d,\beta,p,r\lambda q,B_0,H_0,h,r(C-b)$ are checked positive on $[-1,1]\times[0,1]$. For example
\[
 r\lambda q=A\lambda^2+4r\lambda[yJ_0-(1-y^2)\partial_yJ_0]
                    -r(1-y^2)(J_0-2\partial_y\lambda)^2 .
\]
The boundary check at $s=R$ uses the inner values and $\kappa=\sqrt{w\lambda}$:
\begin{equation}\label{eq:seam}
     H_{22,s}+2H_{12,t}+R H_{11}+\kappa H_{22}-b/\kappa>0 .
\end{equation}
Equivalently, at $z=1$,
\[
 \sqrt{r\lambda}\big(4H_{0,z}+2\partial_t(\sin(4t)K_0)+B_0\big)
                  +\sqrt2\,(\lambda H_0-rb)>0.
\]
For $s>R$ take $H_{11}=H_{12}=0$ and
\[
      H_{22}(t,s)=b/\kappa^2+(H_{22}(t,R)-b/\kappa^2)e^{-\kappa(s-R)}.
\]
Reflect at the negative endpoint. The extended trace is bounded below by a positive constant. Formula~\eqref{eq:C} gives $C=b$ off the strip. At $R$, continuity of $H_{22}$ leaves just the inner derivative minus the outer derivative in $-H_{22,ss}$, times the line measure. The jumps of $H_{12}$ and $H_{11}$ add $2H_{12,t}+R H_{11}$. The total coefficient is precisely \eqref{eq:seam}, with the same sign at $-R$. This proves the required distributional bound.

\section{From excess to a two-point certificate}\label{sec:dual}
\subsection{Projected-width bounds}
For a fixed $k\in[0,1]$ use the unnormalized orthogonal normals $(1,k),(-k,1)$. Set
\[
 x=\tfrac12\big(E(1,k)+E(-k,1)\big),\qquad
 y=\tfrac12\big(E(1,k)-E(-k,1)\big),
\]
writing $E(a,b)=E((a,b))$. The 20 equal subintervals of $[0,1]$ have rows $(S,M_0,a,b_0,c,f)$ given in the \code{fee} array of \code{direction.json}, in units of $10^{-7}$. Either adjacent row can be used at a shared endpoint.

For $F=(F_1,F_2)\in\VV$ set $u_F=(F_2,-F_1)$. The inequalities $E(u_F)\ge0$ imply that for nonnegative $\omega_F$ and arbitrary $L_D$,
\begin{equation}\label{eq:lp}
          \sum_D z_D L_D\le
       \max_D\left(L_D+\sum_F\omega_F B_D(u_F)\right).
\end{equation}
For each $k=i/20$, $0\le i\le20$, the array \code{multipliers} gives two vectors of 32 nonnegative entries in units of $10^{-9}$. The label order is $(1,k')$ with $k'$ increasing over the slopes in Table~\ref{tab:prices} and their negatives, then $(k',1)$ in the same order omitting the two extremes. Apply \eqref{eq:lp} first to the average of $B_D(1,k), B_D(-k,1)$ and then to $B_D(1,k)$. Rational substitution bounds the two maxima by $S,M_0$ of each adjacent row. The second maximum is also bounded by $0.84$ at $k=0$ and $0.57134$ at $k=1$.

These tests apply to any square symmetry of the distribution $z$ by permuting its entries. In particular the bound on $x+y$ applies to $x-y$ as well. The three functions $x,x+y,x-y$ are convex in $k$, since the subtracted width $1+k$ is affine. Hence throughout each interval
\begin{equation}\label{eq:caps}
    0\le x\le S\le M_0,\qquad 0\le x\pm y\le M_0 .
\end{equation}
For arbitrary $t$ put $w_0=\max(|\cos t|,|\sin t|)$ and $k_0=\min(|\cos t|,|\sin t|)/w_0$. Convexity using just $k=0,1$ gives the continuous bound used in Section~\ref{sec:analytic},
\begin{equation}\label{eq:M}
        E(t)\le M(t)=w_0(0.84-0.26866\, k_0).
\end{equation}

\subsection{A quadratic majorant}
With $P(x)=ax^2+b_0x+c-x^3$ the arithmetic checks for each row are
\[
   P(x)\ge0,\qquad
   P(x)+(f-3x)\min(x,M_0-x)^2\ge0,\qquad 0\le x\le S .
\]
The two cases separated at $M_0/2$ involve only cubics. Since the difference to be bounded is affine in $y^2$ and $0\le y^2\le\min(x,M_0-x)^2$, this proves
\begin{equation}\label{eq:cubic}
                  x^3+3xy^2\le ax^2+b_0x+c+fy^2.
\end{equation}
Write
\[
 U_D=\frac{B_D(n_t)+B_D(n'_t)}{2w_0},\qquad
 V_D=\frac{B_D(n_t)-B_D(n'_t)}{2w_0}.
\]
Then $x=\sum z_D U_D$ and $y=\sum z_D V_D$ obey \eqref{eq:cubic} with the row for $k_0$, by symmetry. The average of $E(t)^3$ and $E(t+\pi/2)^3$ is $w_0^3(x^3+3xy^2)$. As $\Lambda$ has period $\pi/2$, define
\begin{equation}\label{eq:fee}
 \Psi(D,F)=\frac4W\halfint \Lambda w_0^3
         \left[a U_D U_F+\frac{b_0}2(U_D+U_F)+c+fV_D V_F\right]\dd t .
\end{equation}
It follows that $(4/W)\halfint\Lambda E^3\dd t\le\EE_j\Psi(D_X,D_Y)+o(1)$, using $z_j\to z$ in a finite sum.

For the linear term put
\begin{equation}\label{eq:flux}
 f_X=\frac{2c_{D_X}}{W}\halfint a_X(t)w(t) h(t,u_X(t))\dd t .
\end{equation}
Changing variables on each segment gives
\[
 \halfint\int_{\RR} wh e_j\dd s\dd t=\tfrac W2\EE_j f_X-W+o(1).
\]
The error is bounded by $\pi\|wh\|_\infty\delta_j$ on the inner strip. Lemma~\ref{lem:pair} and Proposition~\ref{prop:det} now imply
\begin{equation}\label{eq:upper}
 \EE_j \KK(X,Y)\le\EE_j R_0(X,Y)+o(1),\qquad
      R_0(X,Y)=f_X+f_Y+\Psi(D_X,D_Y)-4 .
\end{equation}

\subsection{Moment inequalities and a sufficient pointwise test}
For each covector $u$ in Table~\ref{tab:hats}, subdivide $[-\|u\|_1/2,\|u\|_1/2]$ into $n$ equal subintervals. For every knot let $\chi$ denote the continuous piecewise linear hat with value 1 there and 0 at all other knots. Put $I_\chi=\int\chi$, equal to $\|u\|_1/n$ at an interior knot and half this at an endpoint. Define
\begin{equation}\label{eq:hat}
            \xi_{u,\chi}(X)=c_{D_X}|u\cdot D_X|\chi(u\cdot X)-I_\chi .
\end{equation}
The expectation of the first term integrates the projection multiplicity against $\chi$. Thus $\EE_j\xi_{u,\chi}\ge-|u|\delta_j$. The 356 hats are followed by the six entries
\begin{equation}\label{eq:six}
 \begin{gathered}
 c_D-2,\quad T-c_D,\quad 1.84-c_D|D_1|,\quad 1.84-c_D|D_2|,\\
 2.57134-c_D|D_1+D_2|,\qquad 2.57134-c_D|D_1-D_2|.
 \end{gathered}
\end{equation}
For the first use \eqref{eq:E} in both diagonal directions and $|D_1+D_2|+|D_1-D_2|=2$. The second is nonnegative since $\ell_D\ge1$. For the last four use the axis and diagonal bounds above. Together they give $\EE_j\xi_X\ge-o(1)$ componentwise.

\begin{table}[ht]
\centering
\caption{Ordered groups of covectors. For $a>b>0$ use $(a,b),(a,-b),(b,a),(-b,a)$ in that order. Within each family the knots increase from left to right.}\label{tab:hats}
\smallskip
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Representatives & $n$ & Covectors & Entries\\
\midrule
$(1,0),(0,1),(1,1),(1,-1)$ &16&4&68\\
$(3,1)$ &16&4&68\\
$(2,1)$ &12&4&52\\
$(3,2)$ &20&4&84\\
$(9,1)$ &20&4&84\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}\label{prop:dual}
Suppose the fields and marks above are admissible. Suppose that there are bounded measurable vector functions $\phi_X,\pp_X\in\RR^{362}$ and $\gram_X\in\RR^{112}$, and an entrywise nonnegative matrix $\UU$ such that
\begin{equation}\label{eq:positivity}
                  \phi_X\ge\xi_X,\qquad \pp_X\ge\UU\phi_X .
\end{equation}
If for some $\ee>0$ and every pair of states
\begin{align}
 \KK(X,Y)&\ge R_0(X,Y)+\DD(X,Y)+\ee,\label{eq:lower}\\
 \DD(X,Y)&=\pp_X\cdot\phi_Y+\pp_Y\cdot\phi_X+\gram_X\cdot\gram_Y,\nonumber
\end{align}
then $L_{\rm in}>T$.
\end{proposition}
\begin{proof}
If $L_{\rm in}\le T$, the sequence of Section~\ref{sec:red} gives \eqref{eq:upper}. Both $\EE_j\phi_X$ and $\EE_j\pp_X$ are bounded and at least $-o(1)$ componentwise. Independence gives
\[
 \EE_j\DD=2(\EE_j\pp_X)\cdot(\EE_j\phi_X)+|\EE_j\gram_X|^2\ge-o(1).
\]
Taking expectations in \eqref{eq:lower} gives $\ee\le o(1)$, a contradiction.
\end{proof}
The actual rounded functions $\phi$ will be used on both sides of \eqref{eq:positivity} where applicable and in $\DD$. This distinction matters because individual entries of $\pp_X$ can be negative.

\section{Checking the fields and constructing the marks}\label{sec:local}
The numerical part of the proof is an existence certificate. For clarity we call the programs in \code{proof230} and \code{audit230} verifiers A and B, respectively. They read the same four files. Either set of successful checks suffices. This section describes the local computations and Section~\ref{sec:pairs} describes the pair computation.

\subsection{Elementary rules}
For $0\le x\le1$ write $B_i^m(x)=\binom mi x^i(1-x)^{m-i}$. These Bernstein basis functions are nonnegative and sum to 1. The coefficients of $x^r$ in degree $m\ge r$ are $\binom ir/\binom mr$ for $i\ge r$ and zero otherwise. On a triangle the degree-two basis consists of $\alpha_i^2$ and $2\alpha_i\alpha_j$ for $i<j$, in barycentric coordinates. Products of such bases for different variables have the same convex hull property. We enclose polynomial ranges by coefficient bounds, possibly after subdivision. This applies in particular to the cubic tests leading to \eqref{eq:cubic} and the polynomial tests in Section~\ref{sec:fields}. The one-variable seam inequality \eqref{eq:seam} is checked by enclosures on subintervals.

All interval endpoints are rational. When a denominator is fixed, the lower and upper endpoints are rounded outwards. Multiplication takes the hull of the four endpoint products. Reciprocals of positive intervals reverse the endpoints. Square roots are certified by integer square comparisons. These rules apply also to first and second derivatives, propagated by the chain and product rules. Floating-point operations used to suggest candidate data have no role in the acceptance inequalities.

\subsection{Reducing the integrals to moments}\label{sec:quad}
On $0\le k=\tan t\le1$ put $P=1+k^2$, so that $y=1-8k^2/P^2$. Write $h=\sum_{j=0}^7 h_j(y)(2s^2)^j$. Split at the points $i/20$ and the slopes in Table~\ref{tab:prices}. On each interval the signs in the projection factors are fixed. The moments needed there are
\[
 \int\frac{2^j h_j(y) k^i}{r P^{j+3/2}}\dd k
       \quad(0\le i\le2j+1),\qquad
 \int\frac{\Lambda(t) k^i}{P^{5/2}}\dd k\quad(0\le i\le2).
\]
Indeed $\dd t=\dd k/P$ and $u_X=(X_1+kX_2)/\sqrt P$. For \eqref{eq:flux} the polynomial multiplying the first integrand before inserting $k^i$ is $c_D|D_1+kD_2|(X_1+kX_2)^{2j}$, with the final factor $2/W$ applied afterwards. For $W$, integration over $I_t$ gives the multiplier $(1+k)^{2j+1}/(4^j(2j+1))$. For \eqref{eq:fee}, the expression in brackets is quadratic in $k$. Use the four images with normals proportional to $(1,\pm k),(\mp k,1)$ and apply the same coordinate changes to positions and labels. Thus $f_X$ is a polynomial in position of degree at most 14 for each label.

Verifier A maps intervals of length at most $1/144$ to $[-1,1]$ and uses degree-16 polynomials with uniform remainders in units of $10^{-40}$. The sum of absolute coefficients bounds the sup norm, including the error from truncating products. For the reciprocal and square root of a positive function $F$ with polynomial approximation $G$ to the desired result we use
\[
 \|1/F-G\|_\infty\le\frac{\|1-FG\|_\infty}{\inf F},\qquad
 \|\sqrt F-G\|_\infty\le\frac{\|F-G^2\|_\infty}{\inf G}\quad(\inf G>0).
\]
Integrate the polynomial and add the enclosure from the uniform error. Verifier B divides into intervals of length $l\le1/240$ and uses 32 equal midpoint panels on each. If the second derivative lies in $[a,b]$, the exact integral minus the midpoint sum lies in $l^3[a,b]/(24\cdot32^2)$ by Taylor's formula. Both give
\[
                     0.364383658<W<0.364383660 .
\]
Each uses its own sharper interval in subsequent tests.

\subsection{Spatial coverage and symmetry}\label{sec:cover}
Represent positions as row vectors acted on from the right by the order-eight square group $\Group$. The fundamental triangle $0\le X_2\le X_1\le1/2$ is covered by 4352 closed triangles in \code{mesh.json}. The denominator of vertex coordinates is $11071614153600$. There are 1385 original vertices and 872 successive midpoints of earlier vertices. All triangles are positively oriented, lie in the fundamental triangle, have total area $1/8$, and each has diameter at most $17/1000$.

Verifier A cancels oppositely oriented internal edges and checks that what remains is exactly the oriented boundary. Away from all edges, additivity of winding numbers gives coverage once. Closedness finishes the argument. Verifier B checks disjoint interiors by bounding boxes and separating edges. The area sum and closedness then suffice. For every covector in Table~\ref{tab:hats} the three projected vertices of each triangle belong to one closed knot interval, so \eqref{eq:hat} is affine there. Verifier A also checks this condition on each edge used to define a midpoint.

Transform the label with the position, up to sign. Pull the normal back by the inverse symmetry for the mark. Under reflection the signs of the angular velocity and of $\sin4t$ change together. Under reversal of the normal both $u_X$ and $v_X$ change sign. The field formulas show that \eqref{eq:markcap} and \eqref{eq:markode} are invariant. The symmetry action on the vector functions will be specified below. If several triangle representations are possible, choose the first in a fixed ordering. The functions are measurable. All representations are covered by the checks, including both sides of every boundary.

\subsection{Polynomial angular charts}
Use the normals $(1,k)/\sqrt P$ and $(-k,1)/\sqrt P$ for $-1\le k\le1$ in each chart. The knot list in \code{mesh.json} in units of $10^{-6}$ gives 256 intervals per chart. Write
\[
 \begin{aligned}
 l&=\sqrt P\,a_X,\qquad g=\sqrt P\,m_X,\qquad
 L=H_{22}-2v_X H_{12}+v_X^2 H_{11},\\
 V&=(3/2+w(A+\lambda v_X^2))/P^2,\qquad
 F_1=(C-b)/P^2,\qquad F_2=d/P^2,\qquad Y_i=4wQ_i/P^4 .
 \end{aligned}
\]
The fields are evaluated at $s=u_X$. On each interval, $l$ is affine. All its zeros are knots. Since $\dd k/\dd t=P$, we have $m_X''(t)=P^{3/2}g''(k)-m_X(t)$. For $l>0$, the two mark conditions in the interior of an interval become
\begin{equation}\label{eq:markchart}
 U=lh-Lg\ge0,\qquad lF_i-Vg+g''+\sqrt{U lY_i}\ge0,\qquad i=1,2.
\end{equation}
Here and below derivatives of $g$ refer to $k$.

For each spatial vertex and label specify an endpoint value of $g$ and a number $R_a$ at each angle knot $k_a$. The two respective denominators are $10^{14}$ and $10^9$. On $k=k_a+\theta\Delta$, $\Delta=k_b-k_a$, define $g$ by its endpoints $g_0,g_4$ and
\[
               -g''=l((1-\theta)R_a+\theta R_b).
\]
With $u=l_aR_a$, $v=(l_bR_a+l_aR_b)/2$ and $w_1=l_bR_b$ the other three quartic Bernstein coefficients are
\begin{align*}
 g_1&=(3g_0+g_4)/4+\Delta^2(3u+2v+w_1)/48,\\
 g_2&=(g_0+g_4)/2+\Delta^2(u+2v+w_1)/24,\\
 g_3&=(g_0+3g_4)/4+\Delta^2(u+2v+3w_1)/48.
\end{align*}
These follow by taking second differences. The candidates are generated afresh by numerical iteration. No convergence assumption is made. Verify that all five coefficients are nonnegative and $g=0$ whenever $l=0$. Endpoints are shared, including the cyclic endpoint of the two charts. Since $\dd m_X/\dd t=\sqrt P\,g'-kg/\sqrt P$, check $g'_+-g'_-\ge0$ at ordinary knots and $g'_+-g'_-+g\ge0$ at changes of chart. At a zero of $l$, the jump condition follows from nonnegativity and vanishing of $g$.

Within a spatial triangle interpolate barycentrically and multiply by one constant $\sigma\in(0,1]$ for the triangle and label, common to all angles. This preserves every jump condition. Spatial continuity across different triangles is unnecessary.

\subsection{Verification between the knots}
On a product of one spatial triangle and one angular interval, bound $h,F_i,Y_i$ below and $L,V$ above by functions affine separately in space and $k$. For the angular variable an upper bound $D$ on the second derivative permits a lower bound by endpoint interpolation less $D_+\Delta^2/8$. For the upper bound apply the same rule to the negative.

For space at fixed angle let $a,c$ be the ranges of $s=u_X$ and $v=v_X$ on a triangle. The barycentric variance of $s$ is at most $a^2/4$. For $h,F_1$ a lower bound is the vertex interpolant less $(\sup\partial_{ss})_+a^2/8$, where the derivative is of the respective function. The functions $Y_i,F_2$ are spatially constant, and $V$ is convex in position. For $L$ we have $L_{vv}=2H_{11}>0$, so $L+Ds^2/2$ is convex for
\[
 D\ge\max\left\{0,\sup\left(-L_{ss}+\frac{L_{sv}^2}{2H_{11}}\right)\right\}.
\]
One may therefore add $Da^2/8$ to its interpolant. Another valid addition is $(\sup(-L_{ss}))_+a^2/8+\sup|L_{sv}|\,ac/4$, by Taylor expansion from the barycenter to the vertices and Cauchy--Schwarz. Verifier A bounds the angular error at each vertex and then the spatial error over the whole angular interval. Verifier B starts with the spatial error at the two angular endpoints and then bounds the angular error over a bounding box of the triangle. Angular derivative bounds use 12 and 6 subdivisions respectively.

Denote the three quantities inside and outside the square root in \eqref{eq:markchart} by $U$, $W_i=lY_i$, $Z_i=lF_i-Vg+g''$. Use lower bounds on these three quantities. In a common nonnegative partition of unity, it suffices that every triple of coefficients $(u,w_i,z_i)$ satisfy
\begin{equation}\label{eq:cone}
          u\ge0,\qquad w_i\ge0,\qquad \min(z_i,0)^2\le uw_i .
\end{equation}
Indeed $\sum_j\alpha_j\sqrt{u_jw_{ij}}\le\sqrt{\sum_j\alpha_ju_j\sum_j\alpha_jw_{ij}}$. This also proves convexity of the condition. The unrounded triples to which the test is applied depend affinely on $\sigma$, with feasible value at zero. A reduction of $\sigma$ therefore preserves earlier certified inequalities, even when the sufficient test rounds outwards.

\paragraph{Verifier A.}
Write $g$ for the unscaled interpolant. The three polynomials
\[
 l\underline h-\overline L\sigma g,\qquad
 l\underline Y_i,\qquad
 l\underline F_i-\overline V\sigma g+\sigma g''
\]
have degree at most 5 in angle and 2 in space. For a linear times quartic product the $j$th angular coefficient is $((5-j)a_0g_j+j a_1g_{j-1})/5$ with out-of-range terms omitted. In space take averages of the two orders in off-diagonal coefficients. There are $6\cdot6=36$ positions per product cell. At zero endpoints of $l$ both $g$ and $g''$ vanish, so the corresponding inequalities hold automatically. The denominator of $\sigma$ is $2^{20}$.

\paragraph{Verifier B.}
Divide \eqref{eq:markchart} by $l$ for $l>0$. At each vertex form a linear upper bound $G$ for $g/l$. Start with endpoint values of the ratio, using limits at zeros, for instance $4g_1/l_b$ at $l_a=0$. Raise both ends until all quartic coefficients of $lG-g$ are nonnegative. The required increase is at most the maximum coefficient deficit divided by the corresponding degree-four coefficient of $l$, taking the maximum of the individual ratios. At zero coefficients both terms vanish. Interpolate $G$ in space and similarly interpolate $R=(1-\theta)R_a+\theta R_b$. As $L,V$ are nonnegative, apply \eqref{eq:cone} to
\[
       \underline h-\overline L\sigma G,\qquad
       \underline Y_i,\qquad
       \underline F_i-\overline V\sigma G-\sigma R .
\]
Both degrees are at most 2, giving $6\cdot3=18$ positions. Use the original equations at zeros. Here $\sigma$ has denominator $2^{22}$. Each verifier uses its own accepted marks throughout.

\section{Verification on pairs of triangles}\label{sec:pairs}
\subsection{The three vector functions}
On the fundamental triangle give $\phi,\pp,\gram$ values at vertices for each label, then interpolate barycentrically. Use
\begin{equation}\label{eq:vec}
           \pp=\pp^{\rm free}+\lceil\UU\phi\rceil_*,
       \qquad\pp^{\rm free}\ge0,\qquad \UU_{ij}\ge0 ,
\end{equation}
at the vertices where $\pp$ is first constructed. The ceiling is to a specified binary grid. Subsequent interpolation preserves \eqref{eq:positivity}. The permutation $P_g$ induced by $g\in\Group$ on the 362 moments permutes the covectors and reverses the order of knots on a change of sign of a covector. Apply $P_g$ to both $\phi$ and $\pp$ and a signed permutation $S_g$ to $\gram$. Verify the group laws, orthogonality and $P_g\UU P_g^{-1}=\UU$. Thus \eqref{eq:positivity} holds on the entire square.

The file \code{weights.xz} expands to signed little-endian 32-bit integers, with zero-based indices and row-major matrices, in the order in Table~\ref{tab:weights}.
\begin{table}[ht]
\centering
\caption{Input vectors and permutations.}\label{tab:weights}
\smallskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Data & Dimensions & Denominator\\
\midrule
Signed permutations $S_g$ & $8\times112$ &1\\
Matrix $\UU$ & $362\times362$ &$2^{32}$\\
Dictionary & $4393\times474$ &$2^{25}$\\
Combinations & $1385\times32\times3$ pairs & see text\\
\bottomrule
\end{tabular*}
\end{table}
The images of $(x,y)$ in group order are
\[
 (y,x),(x,y),(-y,x),(x,-y),(y,-x),(-x,y),(-y,-x),(-x,-y).
\]
A negative permutation entry $-1-j$ selects the negative of coordinate $j$. For each original vertex and label a pair $(8r+g,m)$ uses dictionary row $r$, transforms its first 362 and last 112 coordinates by $P_g,S_g$ and multiplies by $m/2^{25}$. Sum the three terms to obtain candidates for $\pp^{\rm free},\gram$. Both the combination weights and the first 362 coordinates of every row are nonnegative.

Verifier A uses units of $2^{-25}$ at original vertices. Round the positive term and negative constant in \eqref{eq:hat} upwards separately, and each entry in \eqref{eq:six} upwards. This defines $\phi$. Round the free and Gram vectors to nearest grid points and apply \eqref{eq:vec}. At midpoints take exact averages of all three vectors. Verifier B uses units of $2^{-24}$. Round each difference in \eqref{eq:hat} and \eqref{eq:six} upwards directly at every vertex. Round the free and Gram vectors to nearest grid points at original vertices and upwards at midpoints after averaging. Finally use \eqref{eq:vec} at all vertices. Both constructions ensure $\phi\ge\xi$ throughout each triangle by affinity.

\subsection{Relative symmetry and interpolation}\label{sec:interp}
Simultaneous transformation of two represented states preserves both sides of \eqref{eq:lower}. Move the first to the fundamental triangle and keep the relative transformation of the second. Interchanging the two inverts this transformation. With $n=4352$ triangles there are six self-inverse elements requiring unordered pairs, including the diagonal, and one pair of mutually inverse elements requiring ordered pairs for just one of them. The total is
\[
         6n(n+1)/2+n^2=75\,772\,672,
\]
with $32^2$ label pairs for each. This uses no symmetry of the barrier.

Fix such a case. Let $X_i,Y_j$ be the actual vertices of the two triangles and let $\alpha_i,\beta_j$ be barycentric weights, $i,j\in\{0,1,2\}$. Put $\omega_{ij}=\alpha_i\beta_j$. In $R_0+\DD$ only $f_X,f_Y$ need a spatial interpolation error. For every label both verifiers certify $\nabla^2 f\succeq-9I$ on $[0,1/2]^2$, which suffices by symmetry. Verifier A takes tensor Bernstein coefficients of $\nabla^2 f+9I$ of degree 16 in each variable and checks positive semidefiniteness of $32\cdot17^2=9248$ matrices. Verifier B checks diagonal entries and determinants by interval enclosures on subdivided boxes. Convexity of $f+9|X|^2/2$ gives
\begin{equation}\label{eq:interp}
 f_X-\sum_i\alpha_i f_{X_i}\le
      \tfrac92\sum_{i<s}\alpha_i\alpha_s|X_i-X_s|^2
          \le\tfrac32(17/1000)^2,
\end{equation}
since $\sum_{i<s}\alpha_i\alpha_s\le1/3$. The two errors together cost at most $867/10^6$. Take upper bounds
\begin{equation}\label{eq:Rij}
 R_{ij}\ge\DD(X_i,Y_j)+f_{X_i}+f_{Y_j}+\Psi(D_X,D_Y)-4+\ee+867/10^6.
\end{equation}

For the other side put $D_{ij}=Y_j-X_i$, $\Delta=Y-X=\sum\omega_{ij}D_{ij}$, $Z=\|\Delta\|_\infty$. When $\Delta\ne0$ use the angular chart of its normal. Then $|\Delta|=Z\sqrt P$ and
\[
       \KK(X,Y)=Z A_X(k) A_Y(k),\qquad
       A_X(k)=c_{D_X}g_X(k)\sqrt{2w/(W\sqrt P)} .
\]
Here $g_X$ includes $\sigma$. For each vertex, bound the square-root factor below by an affine function using the second derivative. Multiply by the nonnegative quartic. Choose a nonnegative affine function whose six degree-five coefficients do not exceed those of the resulting product after scaling. At each knot take the smaller of the two adjacent endpoint values and use the smallest $\sigma$ over incident triangles at the vertex and label. This gives continuous piecewise affine lower bounds $A_i,B_j$ for the two families of factors. Barycentric interpolation preserves these lower bounds. It suffices to prove
\begin{equation}\label{eq:target}
          \sum_{ij}\omega_{ij}R_{ij}\le Z\sum_{ij}\omega_{ij} A_i(k)B_j(k),
\end{equation}
where the right side is zero if $\Delta=0$. Nonpositive $R_{ij}$ for all $i,j$ settle the case immediately.

\subsection{Two descriptions of an angular sector}\label{sec:sector}
A convex cone containing the nine $D_{ij}$ contains all possible $\Delta$. For a sector of angle less than $\pi$, let $u(D),v(D)$ be the linear coordinates of $D$ in a basis of its two boundary rays. They are nonnegative in the sector. Write $l=u+v$ and $\theta=v/l$ away from the origin. Both verifiers construct a lower bound for the right side of \eqref{eq:target} of the form
\begin{equation}\label{eq:sector}
       l(\Delta)\sum_{ij}\omega_{ij} a_i(\theta)b_j(\theta)
\end{equation}
with nonnegative piecewise affine functions. At the origin use zero.

\paragraph{Verifier A.}
In the two charts respectively take $(L,M)=(D_y,-D_x),(D_x,D_y)$, allowing a simultaneous sign change. In a common chart with $L>0$, $|M|\le2L$ for nonzero displacements take knots $a<b$ enclosing the slopes $k=M/L$. Then
\[
     u=(bL-M)/(b-a),\qquad v=(M-aL)/(b-a),\qquad l=L,\quad
                  \theta=(k-a)/(b-a).
\]
For $|k|\le1$ simply use the original functions in \eqref{eq:target}. A square symmetry interchanging the axes interchanges charts. The slope changes sign for an orientation-reversing symmetry.

For $1<|k|\le2$ the other chart uses $k'=-1/k$ and $Z=L|k|$. Write $x=|k|$. To bound $\sqrt x A_i(-1/k)$ below, split at the reciprocal knots, on each piece of which $x A_i(-1/k)$ is affine in $x$. For a nonnegative linear candidate $p(x)$ check the four cubic Bernstein coefficients of
\[
                  [x A_i(-1/k)]^2-x p(x)^2
\]
for nonnegativity. Decrease endpoints as needed and take the smaller value across each join. The same rule applies to $B_j$. Each extended chart has 385 knots.

\paragraph{Verifier B.}
Take in counterclockwise order the rays $(k,-1),(1,k)$ and their negatives at all original knots, omitting duplicate corner rays. Find boundary vectors $r_a,r_b$ at most $90^\circ$ apart enclosing the nine displacements, checked by cross products. With $D=u r_a+v r_b$ we have $\|D\|_\infty\le l$. On the chord $D/l=(1-\theta)r_a+\theta r_b$ set
\[
        a_i(\theta)=\frac{\|D\|_\infty}{l}A_i(k),\qquad
        b_j(\theta)=\frac{\|D\|_\infty}{l}B_j(k).
\]
On any original piece, $\|D\|_\infty$ and $k\|D\|_\infty$ are signed coordinates of $D$. Thus these functions are piecewise affine and continuous across chart changes. Since $Z^2/l\le Z$, \eqref{eq:sector} is a lower bound as claimed. With $[\cdot,\cdot]$ the planar cross product, an intermediate ray $r_s$ has
\[
  \theta_s=\frac{[r_a,r_s]}{[r_s,r_b]+[r_a,r_s]},\qquad
  \frac{\|D\|_\infty}{l}=\frac{[r_a,r_b]}{[r_s,r_b]+[r_a,r_s]}.
\]
These numbers are rational. Both methods can subdivide sectors at interior rays and reconstruct the coordinates using the two new boundaries.

\subsection{Linear lower bounds and the interpolation correction}
On the current sector put $a_i^m=a_i(m)$ for $m=0,1$, $\Delta a_i=a_i^1-a_i^0$ and $M_i=\max(a_i^0,a_i^1)$. Set
\[
     e_i=\max_{0\le\theta\le1}
       \big[(1-\theta)a_i^0+\theta a_i^1-a_i(\theta)\big]_+ .
\]
Use the corresponding notation $b_j^m,\Delta b_j,N_j,f_j^{\rm err}$ for $b_j$. These maxima need only be checked at the knots. Define linear functions
\begin{align}
 G^0_{ij}(D)&=u(D)a_i^0 b_j^0+v(D)a_i^1 b_j^1,\nonumber\\
 E_{ij}&=e_i N_j+f_j^{\rm err} M_i+(\Delta a_i\Delta b_j)_+/4,\nonumber\\
 G_{ij}(D)&=G^0_{ij}(D)-l(D)E_{ij}.                              \label{eq:G}
\end{align}
The product of the two chords differs from the chord of the products by $-\theta(1-\theta)\Delta a_i\Delta b_j$. Replacing the chords by the actual nonnegative functions costs at most $e_i N_j+f_j^{\rm err} M_i$ in the lower bound, by first clipping the two functions above at their chords. Thus $l(D)a_i(\theta)b_j(\theta)\ge G_{ij}(D)$ on the sector. It suffices there to show
\begin{equation}\label{eq:linear}
                  \sum_{ij}\omega_{ij}(R_{ij}-G_{ij}(\Delta))\le0 .
\end{equation}

For any linear functions $T_{ij}$ the exact correction for using vertex displacements is
\begin{align}
 &\sum_{ij}\omega_{ij}\big(T_{ij}(D_{ij})-T_{ij}(\Delta)\big)\nonumber\\
 &=\sum_j\beta_j\sum_{i<s}\alpha_i\alpha_s
                    (T_{ij}-T_{sj})(X_s-X_i)\nonumber\\
 &\quad+\sum_i\alpha_i\sum_{j<t}\beta_j\beta_t
                    (T_{ij}-T_{it})(Y_j-Y_t).                       \label{eq:cov}
\end{align}
To see this, write $D_{ij}-\Delta=\sum_s\alpha_s(X_s-X_i)+\sum_t\beta_t(Y_j-Y_t)$ and pair opposite orders.

\subsection{First tests on a whole sector}
Take a sector containing all nine displacements and let
\[
  L_*=\max_{ij}l(D_{ij}),\quad M=\max_i M_i,\quad N=\max_j N_j,\quad
  d_a=\max_i|\Delta a_i|,\quad d_b=\max_j|\Delta b_j|.
\]
Using \eqref{eq:G} and \eqref{eq:cov} it suffices to check
\begin{multline}\label{eq:screen}
  \max_{ij}\big(R_{ij}-G^0_{ij}(D_{ij})\big)
        +L_*\big(N\max_i e_i+M\max_j f_j^{\rm err}+d_a d_b/4\big)\\
                          +C_X+C_Y\le0,
\end{multline}
where $C_X,C_Y$ bound the two terms of \eqref{eq:cov} with $T=G^0$.

Verifier A sets $z=(v-u)/2$. Let $\rho_l,\rho_z$ be the ranges of $l(D_{ij}),z(D_{ij})$ over $i$ for fixed $j$ (independent of $j$). Put $s_a=\max_m\osc_i a_i^m$, $t_a=\osc_i\Delta a_i$. With $P^m_{ij}=a_i^mb_j^m$ we have
\[
 G^0_{ij}=l(P^0_{ij}+P^1_{ij})/2+z(P^1_{ij}-P^0_{ij}).
\]
The coefficient ranges in $i$ are bounded by $s_aN$ and $t_aN+s_ad_b$. The first term of \eqref{eq:cov} is a weighted sum of conditional covariances. Since $|\cov(U,V)|\le\osc(U)\osc(V)/4$, one may take
\[
            C_X=(\rho_l s_aN+\rho_z(t_aN+s_a d_b))/4.
\]
Interchange the roles for $C_Y$.

Verifier B uses the three pairs $i<s$. For each let $D=X_s-X_i$, $A=a_i^0-a_s^0$, $B=a_i^1-a_s^1$. Take
\[
        H_X=\max_{i<s}(u(D)A+v(D)B)_+,\qquad
        J_X=\max_{i<s}|v(D)B|.
\]
Writing $b_j^1=b_j^0+\Delta b_j$ bounds each summand before weighting by $H_XN+J_Xd_b$. As $\sum_{i<s}\alpha_i\alpha_s\le1/3\le1/2$, one may take $C_X=(H_XN+J_Xd_b)/2$. For $C_Y$ use displacements $Y_j-Y_t$. Every case left undecided by the initial tests goes to refinement.

\subsection{Refinement by the first verifier}
Subdivide the sector at knots as necessary and use \eqref{eq:G} separately in each subsector. It is only necessary to establish \eqref{eq:linear} when $\Delta$ belongs to the subsector, even if some $D_{ij}$ are outside. In $(L,M)$ coordinates round both coefficients of $G_{ij}$ down to multiples of $1/(4\cdot2^{40})$ and subtract two more units from the coefficient of $L$. As $|M|\le2L$ this is still a linear lower bound in the subsector. Use this same linear function everywhere below, including on vertex displacements outside the subsector.

Define
\begin{align*}
 C_j^X&=\max_{i<s}\big[(G_{ij}-G_{sj})(X_s-X_i)\big]_+,\\
 C_i^Y&=\max_{j<t}\big[(G_{ij}-G_{it})(Y_j-Y_t)\big]_+,\\
 V_{ij}&=3\big(R_{ij}-G_{ij}(D_{ij})\big)+C_j^X+C_i^Y.
\end{align*}
By \eqref{eq:cov} the left side of \eqref{eq:linear} multiplied by three is at most $\sum\omega_{ij} V_{ij}$. Choose either of the two linear inequalities $U(\Delta)\ge0$ defining the subsector. If a common $\tau\ge0$ satisfies
\begin{equation}\label{eq:tau}
                V_{ij}+\tau U(D_{ij})\le0\qquad\text{for all }i,j,
\end{equation}
averaging proves the desired result. After clearing denominators write each condition as $p+\tau q\le0$. An integer multiplier suffices. Impose the upper bound $\lfloor-p/q\rfloor$ for $q>0$, the lower bound $\lceil p/(-q)\rceil$ for $q<0$, and $p\le0$ for $q=0$. A nonempty intersection with the nonnegative integers for either boundary proves the claim.

\subsection{Refinement by the second verifier}
Round the two Cartesian coefficients of $G_{ij}$ down to multiples of $2^{-34}$, obtaining $\widetilde G_{ij}$. Add $2\cdot2^{-34}$ to $R_{ij}$ to obtain $\widetilde R_{ij}$, since each Cartesian displacement is at most 1 in absolute value. Set $H_{ij}(D)=\widetilde R_{ij}-\widetilde G_{ij}(D)$. The polynomial
\[
   \sum_{ij}\omega_{ij}H_{ij}(\Delta)
       =\sum_{ijst}\alpha_i\beta_j\alpha_s\beta_t H_{ij}(D_{st})
\]
is quadratic in each triangle. For $i\le s,j\le t$, four times its corresponding Bernstein coefficient is
\begin{equation}\label{eq:four}
 H_{ij}(D_{st})+H_{st}(D_{ij})+H_{it}(D_{sj})+H_{sj}(D_{it}).
\end{equation}
This averages the two orders for each index pair, repeating terms at equal indices. For either boundary form $U(D)=[r_a,D]$ or $[D,r_b]$, the corresponding coefficient of $U(\Delta)$ is $(U(D_{ij})+U(D_{st}))/2$ because $D_{ij}+D_{st}=D_{it}+D_{sj}$. Thus one may add a common nonnegative multiple of $U(D_{ij})+U(D_{st})$ to \eqref{eq:four} and test all 36 coefficients for nonpositivity as in \eqref{eq:tau}.

\paragraph{Spatial subdivision.}
If a common sector is unavailable or a subsector remains undecided, bisect an edge of a spatial triangle and require both children to pass. At new vertices average the corresponding parent bounds, rounding $R_{ij}$ upwards and the mark bounds downwards. This restricts the already interpolated data, so \eqref{eq:interp} is charged only once. The children are closed and cover the parent. At $\Delta=0$ both boundary forms and all linear lower bounds vanish. Cases covering many directions near the origin can use the immediate nonpositivity test on the $R_{ij}$ or further spatial subdivision. Exhausting a precision or recursion limit without a proof is a failure.

\section{Arithmetic and verification results}\label{sec:verification}
\subsection{Rounding and integer ranges}
We record the units used in the main comparisons in Table~\ref{tab:units}. All roundings are included in the inequalities.
\begin{table}[ht]
\centering
\caption{Fixed-point units.}\label{tab:units}
\smallskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Quantity & A & B\\
\midrule
Angular differentiation & $2^{-34}$ & $2^{-37}$\\
Mark scale $\sigma$ & $2^{-20}$ & $2^{-22}$\\
Mark lower bounds in the pair tests & $2^{-20}$ & $2^{-22}$\\
Original vector entries & $2^{-25}$ & $2^{-24}$\\
Vertex upper bounds $R_{ij}$ & $2^{-20}$ & $2^{-21}$\\
Coordinates $u,v$ in \eqref{eq:screen} & $2^{-26}$ & $2^{-24}$\\
Barycentric weights in subdivision & $2^{-16}$ & $2^{-16}$\\
\bottomrule
\end{tabular*}
\end{table}
For \eqref{eq:screen} round nonnegative $u,v$ down when bounding $G^0(D_{ij})$ from below and add two units for an upper bound on $l$. If $\theta$ rounds down to $\theta_0$ with unit $e$, bound the chord above by $(1-\theta_0)a^0+(\theta_0+e)a^1$. Verifier B rounds $Z/l$ down at intermediate knots. Subtract the lower bound at the knot and take the positive part to bound the chord deficit.

Verifier A adds two units to the computed range of $l$, and to the range of $v-u$ before dividing by two with upwards rounding for $z$. In verifier B a difference of two rounded-down coordinates has error at most one unit. Thus the correction to the expression in $H_X$ is at most $e(|A|+|B|)$, and that to $J_X$ at most $e|B|$, with $e$ now the coordinate unit. Upper bounds on product errors and correction terms are rounded up.

The programs use Python integers and rational numbers and C++ signed integers of 32, 64 and 128 bits. For instance in A the sum of absolute values of the common part of $\phi$ is at most 128 and of the sparse part at most 256, and coordinates of $\pp,\gram$ are bounded by 2 in absolute value. The absolute sum bound for the three dot products is then $4(128+256)+4\cdot112=1984$, below $2^{61}$ after multiplication by $2^{50}$. In B the corresponding bound is $2\cdot1.25(96+225)+112$ at scale $2^{48}$. The other terms in \eqref{eq:Rij} together require less than 29 in real units. The resulting entries fit in signed 32 bits at the indicated scales. Wider intermediate quantities use 128-bit arithmetic. The compilation commands enable signed overflow traps.

\subsection{The computation at 2.3}
Run the following commands at the root of the supplementary archive.
\begin{quote}\small\ttfamily
python3 -I -B proof230/verify230.py\\
python3 -I -B audit230/audit230.py
\end{quote}
They use 64-bit Python with its standard library including \code{lzma} and a C++20 compiler supporting signed 128-bit integers. We used Python 3.12.10 and Apple Clang 17 on macOS arm64. The two implementations share the four input files in \code{proof230}. Each computes all its own intermediate data. The programs check the arithmetic described here. The analytic arguments and the correspondence of the algorithms with the source code require mathematical review.

\begin{table}[ht]
\centering
\caption{Counts for the original target $23/10$. The local coefficient counts include automatic zeros. Refinement counts may vary with the candidate marks.}\label{tab:counts}
\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Check & A & B\\
\midrule
Local coefficient positions & $2\,566\,914\,048$ & $1\,283\,457\,024$\\
Minimum $\sigma$ & $1046888/1048576$ & $4187633/4194304$\\
Mark lower bound knots & $36\,978\,688$ & $36\,978\,688$\\
Triangle pairs & $75\,772\,672$ & $75\,772\,672$\\
Including label pairs & $77\,591\,216\,128$ & $77\,591\,216\,128$\\
Cases sent to refinement & $16\,705\,729$ & $20\,948\,154$\\
Angular sectors visited & $53\,848\,951$ & $69\,888\,024$\\
Spatial bisections & $163\,721$ & $29\,109$\\
Maximum spatial depth & 9 & 6\\
Uniform $\ee$ in \eqref{eq:Rij} & $1/2000$ & $1/2500$\\
\bottomrule
\end{tabular*}
\end{table}
The local tests establish \eqref{eq:markcap} and \eqref{eq:markode}, so the determinant estimate gives \eqref{eq:upper}. The vector tests give \eqref{eq:positivity}. The pair tests prove \eqref{eq:target} and hence \eqref{eq:lower}. All cases passed with the positive margins in Table~\ref{tab:counts}. Proposition~\ref{prop:dual} therefore gives
\[
                           L_{\rm in}>23/10 .
\]

\subsection{Direct verification of Theorem~\ref{thm}}\label{sec:direct}
The same four input files support a second choice of parameters. In Sections~\ref{sec:red}--\ref{sec:verification} take
\[
       T=23001/10000,\qquad \ee=1/50000.
\]
The prices $\ell_D$ are unchanged. Recompute $c_D=T/\ell_D$ and all the projection bounds \eqref{eq:lp}. These verify the same caps, including \eqref{eq:M}. Use the new $c_D$ in the flux, fee, moments, kernel factors and vector construction. In particular \eqref{eq:vec} uses the new $\phi$. Keep the curvature allowance $867/10^6$ in \eqref{eq:Rij}. Each of the following commands makes these substitutions and checks the entire certificate afresh.
\begin{quote}\small\ttfamily
python3 -I -B -u proof230/verify230.py -{}-direct\\
python3 -I -B -u audit230/audit230.py -{}-direct
\end{quote}
The combined command \code{python3 -I -B -u reproduce.py} also checks the file manifest and the extra estimates in Appendix~\ref{sec:robust}, using A by default. Append \code{B} to use the second implementation.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Direct verification & A & B\\
\midrule
Cases including labels & $77\,591\,216\,128$ & $77\,591\,216\,128$\\
Cases sent to refinement & $16\,376\,363$ & \directBref\\
Angular sectors visited & $52\,852\,675$ & \directBsectors\\
Spatial bisections & $157\,418$ & \directBcuts\\
Maximum spatial depth & 9 & \directBdepth\\
\bottomrule
\end{tabular*}
\end{center}
\begin{proof}[Proof of Theorem~\ref{thm}]
The complete direct check gives admissible fields and marks, \eqref{eq:positivity}, and \eqref{eq:lower} with the new target and reserve. Proposition~\ref{prop:dual} applies and gives $L_{\rm in}>23001/10000$.
\end{proof}

\appendix
\section{Using the margin to reach 2.3001}\label{sec:bonus}
This appendix proves Theorem~\ref{thm} from either computation at $23/10$, without the direct runs of Section~\ref{sec:direct}. Its two checks are \code{proof230/extra230.py} and \code{audit230/extra230.py}, to be used with the corresponding main run.

Put $T_1=23001/10000$, $\rho=T/T_1$ and $\tau=1-\rho=1/23001$. Suppose $L_{\rm in}\le T_1$ and construct the sequence with price $T_1$. Expectations below refer to the new probability measure. The old functions $f,\KK,\phi,\pp,\gram$ are kept fixed. Recheck \eqref{eq:lp} with $c_D/\rho$ in place of $c_D$. The same multipliers give all bounds \eqref{eq:caps} and \eqref{eq:M}, including both endpoint caps. The fields and marks are therefore admissible without change. Let $\Psi_1$ denote \eqref{eq:fee} recomputed with the new speeds. The kernel in \eqref{eq:kernel} scales by $1/\rho^2$ and the flux by $1/\rho$. Multiplying the new \eqref{eq:upper} by $\rho^2$ gives
\begin{equation}\label{eq:newupper}
    \EE_j\KK\le\EE_j\big[\rho(f_X+f_Y)+\rho^2\Psi_1-4\rho^2\big]+o(1).
\end{equation}

Let $I$ consist of the 356 entries $I_\chi$ followed by $(2,0,0,0,0,0)$. Then $\EE_j\phi\ge-\tau I-o(1)$. Indeed the first term of the old \eqref{eq:hat} now has expectation at least $\rho I_\chi-o(1)$. The two diagonals give $\EE_j c_D\ge2\rho-o(1)$. The old $T-c_D$ is pointwise nonnegative, and the subtracted terms in the last four entries are no larger than the ones using $c_D/\rho$.

Replace $\phi,\pp$ in $\DD$ by $\phi+\tau I,\pp+\tau\UU I$ respectively, leaving $\gram$ unchanged. The resulting $\DD_1$ still has expectation at least $-o(1)$. Add $\DD_1$ to the bracket in \eqref{eq:newupper} and subtract $R_0+\DD$. The difference is exactly
\begin{equation}\label{eq:newcost}
  \tau\left[8-4\tau+\frac{\rho^2\Psi_1-\Psi}{\tau}
                +H_X+H_Y+2\tau I\trans\UU I\right],
 \quad H_X=\pp_X\cdot I+\phi_X\cdot\UU I-f_X .
\end{equation}
Here $H_X$ is scalar, unrelated to the matrix field.

For each label bound $H_X$ from above over all represented vertices of that label, using the maximum over its symmetry orbit. Insert these two label bounds in \eqref{eq:newcost}. On all $32^2$ pairs the bracket is at most $41/4$. The computed upper bounds rounded up to six decimals are $10.018182$ and $10.018958$.

For details of this check, at the vertices where \eqref{eq:vec} is performed the required upper bound is
\[
   (\pp_X^{\rm free})\trans I+\phi_X\trans(\UU+\UU\trans)I
            -\underline f_X+\epsilon_{\rm rnd},
\]
where $\underline f_X$ is a lower bound from the enclosed polynomial. Since $I$ is invariant under $P_g$, dot products of dictionary rows with $I$ can be computed in advance. Each rounding of a free vector or application of the ceiling in \eqref{eq:vec} costs at most one unit times $\sum I_i$. Verifier A uses the actual rounded moments at the original vertices, interpolates upper bounds on the first two terms at midpoints and subtracts the lower flux bound at each vertex separately. Verifier B includes the rounding of the free vector at every midpoint and uses $\phi\le\xi+2^{-24}\one$ with $(\UU+\UU\trans)I\ge0$.

Each triangle fits in a disk of squared radius at most $9/100000$. For right or obtuse triangles verifier A uses a longest side as diameter, and for acute triangles the circumcircle. The maximum squared radius is $188149/2110116096$. Verifier B tries the three edge midpoints and the circumcenter, checking the three distances directly. For any center $O$,
\[
 \sum_i\alpha_i|X_i-X|^2=\sum_i\alpha_i|X_i-O|^2-|X-O|^2 .
\]
By \eqref{eq:interp} the two interpolation losses for $\rho f$ thus total at most $9\rho\cdot9/100000$. All other terms remain separately affine in the two positions. Both original vertex bounds \eqref{eq:Rij} include at least $1267/10^6$ for the combined loss and strict margin. Since
\[
 \frac{1267}{10^6}-\frac{41\tau}{4}-9\rho\frac9{100000}
       =\frac{262267}{23001000000}>\frac1{10^5},
\]
the already proved \eqref{eq:target} exceeds the right side integrand of \eqref{eq:newupper} plus $\DD_1$ by a uniform positive amount. Taking expectations gives a contradiction as before. This proves $L_{\rm in}>2.3001$.\hfill$\square$

\section{An explicit projection deficit}\label{sec:robust}
The direct proof also excludes approximate covers with a specified tolerance. This appendix uses the direct run with $T=23001/10000$ and $\ee=1/50000$. It is independent of Appendix~\ref{sec:bonus}.

\begin{corollary}\label{cor:deficit}
For any finite list $\FF$ of segments in $Q$ of total Euclidean length at most $T$,
\[
          \delta(\FF)>\Delta,\qquad \Delta=10^{-8}.
\]
Consequently $L_{\rm in}\ge T+\Delta=2.30010001$. The deficit is the total missing length in one projection and need not be a single gap.
\end{corollary}
\begin{proof}
In addition to the direct run we use the bounds
\begin{equation}\label{eq:smallbounds}
     W>0.36,\qquad wh\le 1\quad (|s|\le 1/\sqrt2),\qquad
          f_X\le 4,\qquad \Psi(D,F)\le 3/2 .
\end{equation}
Indeed, on the strip the absolute coefficient sums bound $H_{11}<2.4$ and $H_{22}<0.35$, while $r>1$ by its constant term minus the sum of the other absolute coefficients. Thus $wh\le H_{11}H_{22}/r<1$. For $f$ use the largest vertex upper bound plus $867/(2\cdot 10^6)$ by \eqref{eq:interp}. For $\Psi$ take the maximum of the $32^2$ upper bounds. The script \code{deficit.py} checks these scalar bounds and the numerical comparisons below.

\sproof{Restoring the projection inequalities}
Suppose $\delta(\FF)\le\Delta$. Replace segments by the two steps of Section~\ref{sec:red}, and add horizontal segments up to price $T$. This does not increase the deficit. Let $\sigma$ be the price probability of the resulting list, $N$ its contact count, $E_+(t)=\int(N-1)_+\dd s$ and $D(t)\le\Delta$ its missing length. Write $\langle\cdot\rangle_\sigma$ for expectation under $\sigma$ or, for a two-point function, under $\sigma\otimes\sigma$. Write $\langle\cdot\rangle_{\sigma,\nu}$ for expectation under $\sigma\otimes\nu$. For a probability $\mu$ on the states let $E_\mu(u)=\langle B_{D_X}(u)\rangle_\mu$. Then
\[
        E_\sigma(n_t)=E_+(t)-D(t).
\]

Let $\nu$ be uniform arclength probability on the four sides with their tangent labels. Its contacts have weight $T/4$ on each side, since $c_D=T$ for these labels. Almost every offset in the projected interval has two boundary contacts. Hence for continuous $g$ on the interval,
\[
 \langle c_{D_X}|u\cdot D_X|g(u\cdot X)\rangle_\nu
    =\frac T2 \int_{-\|u\|_1/2}^{\|u\|_1/2}g(s)\dd s .
\]
Using $g=1$, $g=\chi$ and $g=wh$ at fixed $t$ with $u=n_t$ for the last choice gives, with $t_0=T/2-1$,
\[
 E_\nu(u)=t_0\|u\|_1,\qquad
 \langle\xi_{u,\chi}\rangle_\nu=t_0 I_\chi,\qquad
 \langle f\rangle_\nu=T .
\]
Define
\[
   \alpha=267\Delta,\qquad \rho=1-\alpha,\qquad
   \omega=\rho\sigma+\alpha\nu.
\]
This is a probability on the states. All uses of the determinant estimate below are for the actual list giving $\sigma$. As $\alpha t_0\ge40\Delta$ and $I_\chi\ge |u|/40$ by Table~\ref{tab:hats}, we have
\begin{equation}\label{eq:fixed}
 E_\omega(n_t)\ge\rho E_+(t)\ge0,\qquad
 \langle\xi_{u,\chi}\rangle_\omega\ge-\rho|u|\Delta+\alpha t_0 I_\chi\ge0.
\end{equation}
Consequently \eqref{eq:lp}--\eqref{eq:M} apply to $\omega$, and \eqref{eq:six} has componentwise nonnegative mean. By \eqref{eq:positivity} and independence, $\langle\DD\rangle_\omega\ge0$. Averaging \eqref{eq:lower} gives
\begin{equation}\label{eq:mixlower}
   \langle\KK\rangle_\omega\ge
   2\langle f\rangle_\omega-4+\langle\Psi\rangle_\omega+\ee .
\end{equation}

\sproof{Two different measures in the pair identity}
Use $B_\sigma=B$ for the list and $B_\nu$ for the four sides with contact weights $T/4$. Each single unweighted contribution is at most $H$ in the positive semidefinite order by \eqref{eq:markcap}. Thus $0\preceq B_\nu\preceq(T/2)H$ almost everywhere. Polarizing Lemma~\ref{lem:pair}, or repeating its change of variables for one ordered cross term, gives
\[
 2\langle\KK\rangle_{\sigma,\nu}
    =\frac4W\halfint\int_{\RR}w B_\sigma:\cof B_\nu\dd s\dd t
    \le T\langle f\rangle_\sigma .
\]
Indeed cofactor is linear and preserves positive semidefiniteness in dimension two, and $B_\sigma:\cof H\le h N$. The same bound holds for weighted contacts, so taking $\nu$ in both slots gives $\langle\KK\rangle_\nu\le T^2/2$.

\sproof{An upper bound with errors}
We have $E_+\le M/\rho$ by \eqref{eq:fixed}. In the proof of Proposition~\ref{prop:det}, use $p^*=(1-\eta/\rho^2)p>0$ before taking any limits. By \eqref{eq:smallbounds} the contribution of missing offsets to the normalized linear term is at most $4\pi\Delta/W<45\Delta$. This gives
\[
 \langle\KK\rangle_\sigma\le 2\langle f\rangle_\sigma-4+45\Delta+
       \frac4W\frac{1-\eta}{1-\eta/\rho^2}\halfint\Lambda E_+^3\dd t .
\]
Multiply by $\rho^2$. Using \eqref{eq:fixed} followed by \eqref{eq:cubic}--\eqref{eq:fee} for $\omega$ bounds the last term after multiplication by $R_*\langle\Psi\rangle_\omega$, where
\[
 R_*=\frac{\rho(1-\eta)}{\rho^2-\eta},\qquad
 0<R_*-1=\frac{\alpha(\rho+\eta)}{\rho^2-\eta}\le 1.1\alpha .
\]
Bilinearity and the bounds for terms involving $\nu$ give
\[
 \langle\KK\rangle_\omega\le\rho^2\langle\KK\rangle_\sigma+
                 \rho\alpha T\langle f\rangle_\sigma+\alpha^2 T^2/2 .
\]
Since $\langle f\rangle_\omega=\rho\langle f\rangle_\sigma+\alpha T$, comparison with \eqref{eq:mixlower} yields
\begin{align*}
 \ee &\le 45\Delta+(R_*-1)\langle\Psi\rangle_\omega
       +\rho\alpha(T-2)\langle f\rangle_\sigma
       +(8-2T)\alpha+(T^2/2-4)\alpha^2\\
     &\le 45\Delta+7\alpha=1914\cdot10^{-8}<1/50000 .
\end{align*}
This contradiction proves the deficit assertion.

Finally, apply Lemma~\ref{lem:approx} to any interior barrier of finite length $L$, with tolerance $\epsilon>0$. Before the price replacement trim the Euclidean length of the approximating segments down to $T$ if necessary. Each removed piece reduces projected coverage by at most its length in any unit direction. Hence
$\Delta<\epsilon+(L+\epsilon-T)_+$. Letting $\epsilon\downarrow0$ proves the claim for the infimum.
\end{proof}

\section*{Verification files}
\noindent\texttt{interior-barriers-23001-verification-v1.zip}\par
\noindent The archive contains the four certificate files, both checkers and the reference logs. \href{https://raw.githubusercontent.com/Lingyiner012/square-barrier-verification/ff5466ced1b13739cfa8b2cadfcdd83a567a65a9/interior-barriers-23001-verification-v1.zip}{Download version 1} from \href{https://github.com/Lingyiner012/square-barrier-verification/tree/ff5466ced1b13739cfa8b2cadfcdd83a567a65a9}{\nolinkurl{github.com/Lingyiner012/square-barrier-verification}} (commit \code{ff5466c}).
After extraction, run \code{python3 -I -B -u reproduce.py A} or replace \code{A} with \code{B} to use the second checker. The SHA-256 digest of the ZIP archive is
\par\noindent{\small\ttfamily 9de88ce914b6401ddbe724ec62ce34ab60880b1b51bde9fd8061c69b986d85df\par}

\section*{Provenance and status}
The human contributor selected the problem, specified the interior-barrier setting and set successive lower-bound targets. The same OpenAI Codex assistant developed the mathematical argument, performed the numerical search, produced the certificate, wrote both verification programs and drafted the manuscript. The programs use different estimates in several steps but share a mathematical design and four input files. They may share errors. A human has checked and understood some, but not all, of the argument. This manuscript has not been peer reviewed or formally verified in a proof assistant. No claim of priority is made.

\end{document}